\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}

\newcommand{\dd}{\mathrm d}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\bfP}{\mathsf P}
\title[Cyclic hyperplane periods]{Cyclic hyperplane periods, their Hodge numbers and the differential rank of products of trinomial coefficients}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
We study the periods of a cycle of pencils of hyperplanes in projective space.
Each pencil carries rational exponents in the open unit interval with integral sum.
A small toric resolution of the product relation gives a smooth model for
the character under consideration. We compute its Hodge polynomial
and use middle convolution to establish irreducibility. When each sum
is one, iterated infinitesimal period maps from a single top form
surject onto all Hodge quotients. The analytic continuations of the coefficientwise
product of $d$ quadratic inverse square roots have rank
$d\binom{d-1}{\lfloor(d-1)/2\rfloor}$ when all factors vary.
For four factors the period rank is twelve. We distinguish the compact
periods from the full sparse GKZ system and from the periods of eight
planes in general position.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and principal results}
The generating function for $T_k(b,c)=[x^k](x^2+bx+c)^k$ factors as
\[
 \sum_{k\ge0}T_k(b,c)t^k
 =\big((1-at)(1-a't)\big)^{-1/2},\qquad
 a=b+2\sqrt c,\quad a'=b-2\sqrt c .
\]
This follows by extracting the constant term of $(1-t(x+b+c/x))^{-1}$.
The case of three factors motivates the present work through
the seven modular curves of \cite{SL}. We allow a different number of
linear factors in each generating function.

Fix $d\ge2$, $n=d-1$, and integers $r_i\ge2$ with $m=\sum_i r_i$.
The indices $i$ are cyclic modulo $d$. Write $[d]=\{1,\ldots,d\}$.
Choose rational $0<\lambda_{ij}<1$ with $\sum_j\lambda_{ij}=1$
for each $i$. Let $B$ be the connected open subset of
$(\CC^*)^m$ given by
\begin{equation}\label{good}
 a_{ij}\ne a_{ik}\quad(j\ne k),\qquad
 \prod_{i=1}^d a_{i,j_i}\ne 1\quad\text{for every selection }(j_1,\ldots,j_d).
\end{equation}
Take the germ on the region $\max|a_{ij}|<1$ given by
\begin{equation}\label{f}
 f(a)=\sum_{k\ge0}\prod_{i=1}^d c_{ik},\qquad
 c_{ik}=[z^k]\prod_{j=1}^{r_i}(1-a_{ij}z)^{-\lambda_{ij}} .
\end{equation}
The coefficient at $k=0$ is one. We consider the local system obtained
by continuing this function along paths in $B$. The dimension of its
complex span is called its continuation rank. All parameters in $B$
are allowed to vary. Equivalently one can divide out by
$a_{ij}\mapsto s_i a_{ij}$, $\prod_i s_i=1$.
This gives $m-d+1$ independent parameters.

\begin{introtheorem}\label{main}
Set
\[
 B_b(t)=\sum_{0\le j\le (b-1)/2}
       \binom{2j}{j}t^j(1+t)^{b-1-2j}\qquad(b\ge1).
\]
There is an irreducible character variation of weight $n$ generated by
the integrand of \eqref{f}. Its Hodge polynomial, with the exponent of
$t$ equal to the holomorphic degree, is
\begin{equation}\label{mainP}
 \bfP(t)=\sum_{J\subsetneq[d]} B_{d-|J|}(t)
                       \prod_{i\in J}(r_i-2).
\end{equation}
The continuation rank and the rank of the differential system generated
by the germ over $\CC(a)$ both equal $\bfP(1)$. In particular the rank
for a product of $d$ trinomial coefficients is
\[
 B_d(1)=d\binom{d-1}{\lfloor(d-1)/2\rfloor}.
\]
\end{introtheorem}

\begin{introtheorem}\label{hig}
The iterated infinitesimal period maps from the top Hodge line
surject onto every Hodge quotient. For $d\ge3$ the first such map
is an isomorphism on the tangent space modulo the rescalings above.
For $d=2$ it has the two extra null directions from projective
transformations of the line. In that case $\bfP(t)=m-3+t$.
\end{introtheorem}

We also consider arbitrary integral row sums
$s_i=\sum_j\lambda_{ij}$ with $1\le s_i<r_i$, retaining the bounds
on each weight. Write $\mathbf s=(s_1,\ldots,s_d)$.

\begin{introtheorem}\label{broad}
For integral row sums the character remains irreducible. Its Hodge
polynomial is
\begin{equation}\label{broadP}
 \bfP_{\mathbf s}(t)=\sum_{J\subsetneq[d]}B_{d-|J|}(t)
 \prod_{i\in J}\big(r_i-s_i-1+(s_i-1)t\big).
\end{equation}
Both the continuation rank of \eqref{f} and its differential rank
equal $\bfP_{\mathbf s}(1)=\bfP(1)$. In particular these ranks are
independent of the weights. For weights obtained from sums one by
a common cyclotomic automorphism, irreducibility persists under every
connected finite \'etale base change.
\end{introtheorem}

The character variation is one eigenspace of a finite abelian covering.
For higher denominators the Hodge polynomial need not be palindromic.
In the double cover case the eigenspace is the anti-invariant cohomology
of the singular quotient. Section~\ref{resolution} determines the extra classes on a specific
smooth model. For four pairs this gives a Calabi--Yau threefold
with Hodge numbers $h^{1,1}=33$, $h^{2,1}=5$ and an infinitesimally
complete family of deformations.

\begin{center}
\begin{tabular}{@{}rrlrr@{}}
\toprule
$d$ & $n$ & Hodge numbers for pairs & General position & Sparse GKZ\\
\midrule
2 &1& $1,1$ & 2 & 4\\
3 &2& $1,4,1$ & 6 & 12\\
4 &3& $1,5,5,1$ & 20 & 32\\
5 &4& $1,6,16,6,1$ & 70 & 80\\
6 &5& $1,7,22,22,7,1$ & 252 & 192\\
\bottomrule
\end{tabular}
\end{center}
Here general position counts the character dimension for $2d$ hyperplanes in
$\PP^{d-1}$ in general position. The sparse GKZ column counts all solutions
of a system on the nonzero coefficients of the cyclic forms. The two
comparisons are established in Section~\ref{comparison}.

\section{Proof strategy and relation to earlier work}
\begin{center}
\begin{tikzpicture}
\node[base] (series) at (0,0) {Cyclic products\\coefficient extraction};
\node[base] (compact) at (5,0) {Product relation\\small toric resolution};
\node[ext] (hodge) at (10,0) {Log Hodge theory\\and fixed part \cite{Del}};
\node[base] (sparse) at (0,-2) {Sparse GKZ\\and general position};
\node[base] (strata) at (5,-2) {Boundary strata\\and affine vanishing};
\node[base] (form) at (10,-2) {Canonical extension\\and top form};
\node[main] (numbers) at (2.5,-4) {Hodge polynomial\\Theorem~\ref{hp}};
\node[main] (deriv) at (7.5,-4) {Iterated derivatives\\Theorem~\ref{gen}};
\node[main] (rank) at (5,-6) {Irreducibility and\\exact rank};
\foreach \x/\y in {series/compact,series/sparse,compact/strata,hodge/form,strata/numbers,strata/deriv,form/deriv,numbers/rank,deriv/rank}
 \draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
The left column compares differential systems. The middle column computes
cohomology with a boundary condition. The right column explains why
varying the parameters detects all the classes counted in the middle.
The diagram describes the proof for sums one. Section~\ref{broadsec}
adjusts the middle column for integral sums, and Section~\ref{mc}
replaces the derivative argument there by relative middle convolution.
The latter proof also works when the top Hodge space has dimension
greater than one.

Hosono, Lian, Takagi and Yau \cite{HLTY} identify charts of the six-line
system $E(3,6)$ with GKZ systems. Their Conjecture~7.4 concerns a toric
covering of the parameter space for $E(d,m)$. Our toric resolution is
in the integration variables, and the parameter space used here is a
specific incidence locus. The construction leaves that conjecture open.
The six-line mirror coordinates are developed in \cite{HLY}. For
general toric double covers see \cite{HLLY}, and for the relation
between GKZ systems, fractional complete intersections and relative
cohomology see \cite{Lee,LZ}. Cyclic covers with hyperplane branching
are also studied in \cite{Ara}. These precedents make the boundary
condition important. We count the character of a particular compact
model of the cyclic integral, including the failure of general position in
higher dimensions. We make no priority claim for the general correspondence
between Euler integrals and GKZ equations.

\section{An incidence locus in the hyperplane problem}\label{comparison}
Put $T=\{(z_1,\ldots,z_d)\in(\CC^*)^d:\prod_i z_i=1\}$ and
$z_i=X_{i+1}/X_i$ on the projective torus. Then
\begin{equation}\label{form}
 \omega=\prod_{i,j}(1-a_{ij}z_i)^{-\lambda_{ij}}
                \bigwedge_{i=1}^{n}\frac{\dd z_i}{z_i}.
\end{equation}
Integration over $|z_1|=\cdots=|z_n|=1$, divided by $(2\pi\mathrm i)^n$,
gives \eqref{f}. Indeed the logarithms are defined by their Taylor
series there, and absolute convergence allows termwise integration.
A monomial survives exactly when its $d$ indices agree. The change
from affine coordinates to consecutive ratios has logarithmic determinant
$\pm1$. With an orientation fixed, \eqref{form} is the standard projective volume
form multiplied by
\[
 \prod_{i,j}(X_i-a_{ij}X_{i+1})^{-\lambda_{ij}} .
\]
The row sums of the exponents cancel the product of the projective
coordinates in the logarithmic denominator. Thus the linear forms
supply a cyclic specialization of the projective integrand for $E(d,m)$.

\begin{proposition}\label{incidence}
For $d\ge3$ the ordered cyclic configurations have moduli dimension
$m-d+1$. For $d=3$ and pairs the construction covers a dense open
of the ordered six-line moduli. For $d\ge4$ it always lies on the
discriminant of the general-position family. With eight planes in
$\PP^3$, two from each pencil, it has exactly four ordinary quadruple
points and no triple lines.
\end{proposition}
\begin{proof}
The normals in each pencil span the coordinate two-plane in the dual
space. Adjacent two-planes meet in a coordinate axis, so the ordered
configuration recovers all axes. Its residual transformations are
diagonal, giving the stated dimension. In the six-line case there are
three projective lines in the dual plane, each spanned by the two
normals of a pair. Generically they form a triangle and one may send
its vertices to the coordinate points. For $d\ge4$ two adjacent
pairs already span only three directions.

For $d=4$ any three normals are independent. Indeed three singles
along a path are independent, and normals of a pair span their
coordinate plane while a further normal has a coordinate outside it.
Among four normals, four singles give determinant $1-\prod_i a_{i,j_i}$.
One pair and two singles give full rank by successively following the
two edges from the paired edge on the cycle. Two disjoint
pairs give full rank as well. Two adjacent pairs vanish at precisely
the remaining coordinate point, with no fifth plane there.
\end{proof}

\begin{proposition}\label{gkz}
For unrestricted hyperplanes in general position with the same
weights, the complement with its rank-one character has middle
cohomology of dimension $\binom{m-2}{d-1}$. The cyclic integral also
satisfies a sparse GKZ system with rank
\[
 \sum_{i=1}^d\prod_{k\ne i}r_k .
\]
\end{proposition}
\begin{proof}
In general position each local monodromy around a component of the
normal crossing boundary is nontrivial. Thus the extension by zero
and derived direct image coincide, by the cohomology of a punctured
polydisc. On the affine complement Artin vanishing and its dual
concentrate the cohomology in degree $n$. Its Euler characteristic
is $\sum_{k=0}^{n}(-1)^k\binom mk(n+1-k)=
(-1)^n\binom{m-2}{n}$ by inclusion-exclusion.

For the sparse system replace each form, indexed by $e=(i,j)$,
by $c_{ei}X_i+c_{e,i+1}X_{i+1}$. The Cayley columns are
$(e_e,e_h)$ for $h=i,i+1$, using the coordinate vectors for
the forms and variables respectively. The Euler parameters are
$-\lambda_e$ for forms and $-1$ for variables, with one redundant
equation. Scaling the coordinates in the integral proves the latter
Euler equations by a change of variables. Differentiating under the
integral gives the box equations, since the two monomials of partial
derivatives use each form and each coordinate equally often.
The configuration is the incidence matrix of a connected bipartite
graph. After a sign change on one part and deletion of a redundant row
it is totally unimodular. In particular the semigroup is normal
(by taking integral vertices in the nonnegative fibre), hence
Cohen--Macaulay by Hochster's theorem \cite{Hoc}. The rank equals
normalized volume for all Euler parameters by \cite{MMW}.

Project the Cayley polytope to the standard simplex on the $m$
forms. Above barycentric coordinates $x_e$ its fibre is the sum of the
segments $x_e[e_i,e_{i+1}]$. In lattice coordinates its ordinary
volume is the sum of $\prod_{e\in I}x_e$ over spanning trees of
the multiple cycle, by the zonotope volume formula and unimodularity.
The product lattice of the two affine spans is the full difference
lattice because the cycle is connected. Each such monomial integrates
to $1/(m+d-2)!$ on the simplex, canceling the normalization factor.
A tree omits one group of edges and chooses one edge from each other
group, proving the formula.
\end{proof}

\section{Compactifying the product relation}
Write $Z_d$ for the closure of $T$ in $(\PP^1)^d$. We also use
the same model with $\prod z_i$ any fixed nonzero constant. These
versions are translates. Let $N=\ker(\sum:\ZZ^d\to\ZZ)$.
We use standard toric conventions as in \cite{CLS}.

\begin{lemma}\label{small}
There is a projective, small, crepant toric resolution $X=X_d\to Z_d$.
Its rays are $e_i-e_j$, $i\ne j$. Writing $H_i$ for the class of a
fibre of $z_i$ on $X$, we have
\[
 K_X=-\sum_i H_i,\qquad H_i^2=0 .
\]
A locus obtained by fixing any $b<d$ of the coordinates to nonzero
finite constants is a translate of $X_{d-b}$, with $X_1$ a point.
\end{lemma}
\begin{proof}
The closure is the hypersurface given by homogenizing
$\prod z_i=1$ to multidegree $(1,\ldots,1)$. Its boundary has positive
numbers of both zero and infinite coordinates. Locally at a boundary
stratum the equation equates two monomials in disjoint sets of
variables, with a unit factor. The hypersurface is regular in
codimension one and Cohen--Macaulay, hence normal. Its fan is the
restriction of the orthant fan to $N_\mathbb R$. This also follows
directly by taking one-parameter limits. A cone labelled by disjoint
nonempty sets $P,Q$ permits positive coordinates in $P$, negative in
$Q$ and zero elsewhere. Write $p=|P|$, $q=|Q|$. The cone has
dimension $p+q-1$, and cutting at sum of positive coordinates one
gives $\Delta_{p-1}\times\Delta_{q-1}$ with vertices $e_i-e_j$.

Triangulate each product by chains in the product order on $P\times Q$
using the natural order on the labels. Indeed, the two barycentric
vectors determine two partitions of the unit interval, and the
lengths of intersections give the unique coupling with chain support.
This is the regular subdivision minimizing the cost with values $-ij$
on the vertices. A crossing can be uncrossed to decrease the cost
strictly. The costs agree on common faces. Adding a sufficiently small
multiple of the resulting piecewise linear function to a strictly convex
support function for the original projective fan yields projectivity.
Every maximal chain is a tree on $P\sqcup Q$, since each step adds
one new vertex. Its edge vectors are a lattice basis on the indicated
support by removal of leaves. This proves smoothness. The subdivision
introduces no rays and adjunction on $Z_d$ gives the canonical class.
The square-zero assertion follows by pullback from $\PP^1$.

A chain of $c$ pairs mapping to the cone interior must use all $p+q$
labels and hence has $c\ge\max(p,q)$. Its torus orbit maps with
relative dimension $p+q-1-c\le\min(p,q)-1$. Twice the latter bound
is strictly smaller than $p+q-1$. This is smallness in the sense of
intersection cohomology. Finally the subfan with specified coordinates
zero in $N$ uses the restricted orders on the remaining labels and is
exactly the fan for the remaining product relation. The projection to
$b$ coordinates splits on the open where these are nonzero and finite,
by splitting the corresponding lattice projection. This proves the
last assertion.
\end{proof}

Put $D_{ij}=\{z_i=1/a_{ij}\}$ on $X$, $D=\sum D_{ij}$, $U=X-D$,
and $\partial X=X-T$. By the lemma and \eqref{good}, $D+\partial X$
has simple normal crossings. Indeed on the dense torus every proper
subset of coordinate characters extends to a coordinate system,
and no $d$ prescribed values occur simultaneously. On a boundary
orbit the free coordinates indexed outside $P\cup Q$ are independent
torus coordinates. The map to these coordinates splits integrally,
by compensating any sum on a single index in $P$. All these statements
hold relatively over $B$.

Choose for each $i$ the least positive integer $l_i$ clearing its
denominators. Take the normalized cyclic cover of $\PP^1$ given by
\[
 y_i^{l_i}=\prod_j(1-a_{ij}z_i)^{l_i\lambda_{ij}} .
\]
It is unramified at zero and infinity by integrality of the sums. Pull the product of these smooth
curves back to $X$ and denote the finite morphism by
$\pi:\widetilde X\to X$. The source is smooth projective. Indeed each
ramified coordinate is locally replaced by an independent root. At
a component with reduced exponent $a/b$ each sheet has
$x=1-a_{ij}z_i=w^b$ and $y_i=w^a$ times a unit. At a boundary
orbit the free coordinate vectors lift as $e_r-e_p$ for one fixed
$p\in P$, giving a simultaneous splitting. Thus the reduced preimage
of $D+\partial X$ is relatively simple normal crossing and the
family is smooth projective over $B$.

The cover is connected. A meridian around the generic point of
$D_{ij}$ acts only in factor $i$, by the power $l_i\lambda_{ij}$
of a primitive $l_i$th root of unity. These powers generate the
factor since $\gcd(l_i,l_i\lambda_{i1},\ldots,l_i\lambda_{ir_i})=1$
by minimality. The meridians therefore act transitively over $U$. For $G=\prod_i\mu_{l_i}$ choose the character
$\chi((\zeta_i))=\prod_i\zeta_i^{-1}$ under pullback by $y_i\mapsto
\zeta_i y_i$. On $U$ denote the associated rank-one summand of
$\pi_*\CC$ by $L$.

\begin{proposition}\label{clean}
The eigenspace $H^k(\widetilde X,\CC)_\chi$ identifies naturally with
$H^k(U,L)=H_c^k(U,L)$ and vanishes for $k\ne n$. In degree $n$
the restriction to $U\cap T$ is injective. The assertions hold also
for the inverse character.
\end{proposition}
\begin{proof}
Each component of $D$ has nontrivial inertia on the chosen character.
The stalk on $D$ of the corresponding eigensheaf is zero. The derived
direct image from $U$ has zero stalks there as well, by the product
of punctured discs calculation. This proves the identifications,
including the compact-support claim. Project $U$ properly to the
complement $U_0$ of the corresponding coordinate divisors in $Z_d$.
This is affine since it is closed in the product of the punctured
projective lines. By smallness the proper direct image of $L[n]$
is perverse. Indeed over a stratum of codimension $s>0$ the dimension
bound gives stalks in degrees strictly less than $s-n$, and duality
gives the costalk bound. Apply Artin vanishing on $U_0$ for ordinary
and compactly supported cohomology \cite{BBD}.

For injectivity, remove from $U$ the toric orbits of positive codimension
in descending order of codimension, always intersected with $U$.
A stratum of codimension $c$ labelled by a chain as above is a product
of a torus and $f=d-p-q$ copies of a punctured multiplicative group,
one for each free coordinate. On each such copy $L$ has nontrivial
monodromy about its prescribed values, hence no $H^0$. A rank-one
system on a product is an exterior product, so the stratum has no
cohomology below degree $f$. Purity for the smooth closed stratum
at this stage shifts cohomology with supports by $2c$. Since
$n-2c\le d-1-p-q=f-1$, the supported group in degree $n$ vanishes.
The long exact sequences give the desired injection.
\end{proof}

\begin{corollary}\label{middle}
Set $W=U\cap T$. The compact character equals the image
\[
 \operatorname{im}\big(H_c^n(W,L)\longrightarrow H^n(W,L)\big).
\]
The same statement holds on every fibre $\prod z_i=b$ with $b\ne0$
and $b\prod_i a_{i,j_i}\ne1$ for every selection. Thus for the
multiplication map on the punctured tori one obtains the middle image
of the exterior product of the one-variable systems in degree $n$.
\end{corollary}
\begin{proof}
Dualizing the injection of Proposition~\ref{clean} for $L^\vee$ gives
a surjection $H_c^n(W,L)\to H_c^n(U,L)$. The natural map in the
statement factors through this surjection, the isomorphism to
$H^n(U,L)$ and the injection into $H^n(W,L)$. For the other fibres
rescale the last coordinate by $b$. These identifications are natural
in families on the regular open by proper base change for the compact
model and local triviality of the relative normal crossing pair.
\end{proof}
For related Hodge calculations with middle multiplicative convolution
see \cite{Martin}. We have specified the image on each fibre directly.
This avoids an inference from a formal iteration of convolution functors
at the singular values of the multiplication map.

\section{Hodge numbers of the compact character}
Write $\mathcal E=(\pi_*\OO_{\widetilde X})_\chi$. The local root
description gives
\begin{align}
 \mathcal E&=\OO_X\left(-\sum_i(r_i-1)H_i\right),&
 (\pi_*\Omega_{\widetilde X}^p)_\chi
   &=\Omega_X^p(\log D)\otimes\mathcal E .\label{eig}
\end{align}
Indeed the meromorphic generator $\prod_i y_i^{-1}$ has a pole of
fractional order $\lambda_{ij}$ along each $D_{ij}$, and a zero of
order one at each corresponding infinity before pullback to $X$.
For regular functions we multiply locally by equations of the branch
divisors, changing the fractional orders to $1-\lambda_{ij}$. On
a root coordinate $w$ with $w^b=x$ the local generator $w^a$,
$0<a<b$, allows the factor $\dd x/x$ for differentials since
$w^a\dd x/x=bw^{a-1}\dd w$. More precisely, for the reduced
exponent $a/b$ above the meromorphic generator $w^{-a}$ becomes
$w^{b-a}$ upon multiplication by $x$, so the exponent for this
character in the differential calculation is $b-a$. These calculations tensor over the
coordinates. The inverse character has bundle $\mathcal E'=K_X$,
as is also clear from $\mathcal E\otimes\mathcal E'=\OO(-D)$.
The eigensheaf of top forms is trivial since
$K_X(D)\otimes\mathcal E=\OO_X$. Its generator is \eqref{form}.
The logarithmic poles along the toric boundary cancel against the
simple zeros contributed by the unique infinite coordinate at a
generic point of each ray. This proves regularity also at higher
codimension by smoothness.

\begin{theorem}\label{hp}
Let $\bfP(t)=\sum_p h^{p,n-p}_\chi t^p$ for
$H^n(\widetilde X,\CC)_\chi$. Then \eqref{mainP} holds.
\end{theorem}
\begin{proof}
For $b\ge1$ put $A_b(t)=\sum_j\binom{b-1}{j}^2t^j$. First
$\chi_y(X_b)=A_b(-y)$, where
$\chi_y(W)=\sum_p\chi(W,\Omega^p_W)y^p$. Here are details of the
toric computation. For $b\ge2$ the polytope spanned by the rays
in Lemma~\ref{small} is cut out in the sum-zero lattice by
$\sum_i\max(v_i,0)\le1$. Its unimodular fan triangulates the
boundary. In the relative interior of a cone of dimension $c$, the
lattice points have positive integral coefficients in the ray basis.
Their sum is the height $\sum_i\max(v_i,0)$. Consequently the
height series multiplied by $(1-t)^{b-1}$ is
$\sum_\sigma t^{\dim\sigma}(1-t)^{b-1-\dim\sigma}$, the $h$-polynomial
of the smooth complete fan. This gives the even Betti numbers of
$X_b$, with pure diagonal Hodge types \cite{CLS}. Directly the
height series equals
\[
 \ct_x\left(\frac{1-t}{(1-tx)(1-x^{-1})}\right)^b
 =(1-t)^b\sum_{k\ge0}\binom{k+b-1}{b-1}^2t^k
 =\frac{A_b(t)}{(1-t)^{b-1}},
\]
by the Euler transformation of $\vphantom{F}_2F_1(b,b;1;t)$. The point $b=1$
gives the same formula.

Write $\lambda_y$ for total exterior power in $K$-theory.
The residue sequence for $\Omega_X^1(\log D)$ and the sequence of
each Cartier divisor give
\[
 \operatorname{ch}\big(\mathcal E\otimes\lambda_y\Omega^1_X(\log D)\big)
 =\operatorname{ch}(\lambda_y\Omega_X^1)
 \prod_i e^{-(r_i-1)H_i}
       \left(\frac{1+y}{1+ye^{-H_i}}\right)^{r_i}.
\]
Each factor is $1+(y-r_i+1)H_i/(1+y)$. Integrating after multiplication
by the Todd class and using Riemann--Roch, a product of $|I|<d$
distinct $H_i$ restricts the unmodified integrand to $X_{d-|I|}$
with trivial normal bundle of rank $|I|$. This contributes
$(1+y)^{|I|}\chi_y(X_{d-|I|})$. This calculation can use arbitrary
nonzero finite values for these fibres. Equation \eqref{eig}, ordinary
Hodge decomposition and Proposition~\ref{clean} now give
\begin{equation}\label{rr}
 \bfP(t)=\sum_{I\subsetneq[d]}(-1)^{d-1-|I|}
        \prod_{i\in I}(t+r_i-1)\,A_{d-|I|}(t).
\end{equation}

In the pair case $r_i=2$, put $W=(1+x)(1+t/x)$.
Then $A_b(t)=\ct_x W^{b-1}$ and \eqref{rr} becomes the constant
term of the polynomial quotient
\[
 \frac{(1+t)^d-(-x-t/x)^d}{W}
 =\sum_{j=0}^{d-1}(1+t)^{d-1-j}(-x-t/x)^j .
\]
This gives precisely $B_d(t)$. In general expand $t+r_i-1$ as
$(1+t)+(r_i-2)$ in \eqref{rr} and first choose the indices for
the second term. This gives \eqref{mainP}. Finally $B_1(1)=1$ and
$B_{b+1}(1)=2B_b(1)+\mathbf1_{2\mid b}\binom{b}{\lfloor b/2\rfloor}$
prove the rank formula by induction.
\end{proof}

\section{Generation by derivatives}
Define the two logarithmic tangent bundles
\[
 M=T_X(-\log(D+\partial X)),\qquad A=T_X(-\log D).
\]
Their sections are vector fields tangent to the indicated components.
The top form identifies $\wedge^q A$ with
$\Omega_X^{n-q}(\log D)\otimes\mathcal E$ by contraction.
We first show why imposing tangency at the toric boundary does not
lose any classes on the diagonal in cohomology.

\begin{lemma}\label{sur}
The map
\[
 H^q(X,\wedge^q M)\longrightarrow H^q(X,\wedge^q A)
\]
is surjective for every $q$.
\end{lemma}
\begin{proof}
By Serre duality the required injection is
\[
 H^{n-q}(\Omega_X^q(\log D)\otimes K_X)
 \longrightarrow
 H^{n-q}(\Omega_X^q(\log(D+\partial X))\otimes K_X).
\]
Use the inverse character. This is precisely the map on $\Gr_F^q$
for restriction from $\widetilde X$ to the inverse image of $U\cap T$.
Indeed $\pi^{-1}(D+\partial X)$ with reduced structure has simple
normal crossings. On the inverse character the logarithmic differentials
allowing poles only along the ramification also give the same local
generators as ordinary differentials there, by the computation after
\eqref{eig}. At the toric boundary the cover has no ramification, and
the ordinary logarithmic generators pull back. Deligne's logarithmic
description of the Hodge filtration and strictness of morphisms of
mixed Hodge structures \cite[(3.2.5), (3.2.13)(ii)]{Del} give the assertion from
Proposition~\ref{clean}. The maps respect the finite group, so passage
to the specified complex eigenspace preserves the injection.
\end{proof}

\begin{lemma}\label{ring}
For each $0\le q\le n$ the group $H^q(\wedge^q M)$ is generated by
products of $q$ elements of $H^1(M)$, via cup and exterior product.
\end{lemma}
\begin{proof}
Invariant logarithmic vector fields of the torus have coordinates
$(v_i)$ with $\sum v_i=0$, where $v_i$ is the value of $\dd\log z_i$.
Tangency at $D_{ij}$ means $v_i$ vanishes there. Hence we have an exact
sequence of bundles
\begin{equation}\label{Mseq}
 0\longrightarrow M\longrightarrow
 E=\bigoplus_i\OO_X(-r_iH_i)\xrightarrow{\ \sum\ }\OO_X
 \longrightarrow0.
\end{equation}
The last map sums inclusions of the ideals of the corresponding
pencils. It is onto since the pencils have no common branch point.

For $I\subsetneq[d]$ the projection to $(\PP^1)^I$ has derived
pushforward of the structure sheaf equal to the structure sheaf.
Indeed the resolution of $Z_d$ has this property by rationality of
toric singularities \cite{CLS}. The hypersurface sequence in
$(\PP^1)^d$ reduces the rest to the vanishing of both cohomology
groups of $\OO(-1)$ on a forgotten factor. The projection formula
and K\"unneth therefore give
\[
 H^j\!\left(X,\OO\left(-\sum_{i\in I}r_iH_i\right)\right)=0
 \quad(j\ne |I|).
\]
For $j=|I|$ the group is the tensor product of the $H^1$ on the
specified factors. In particular $H^q(\wedge^q E)$ is generated by
products of degree-one classes in $E$, and $H^1(M)\to H^1(E)$ is
onto since $H^1(\OO_X)=0$.

Wedge powers of \eqref{Mseq} give exact sequences
\[
 0\to\wedge^q M\to\wedge^q E\to\wedge^{q-1}M\to0
 \qquad(1\le q\le n).
\]
The connecting map is cup and wedge with the extension class in
$H^1(M)$ up to sign. This follows by lifting $1$ locally and wedging
such a lift with a section of $\wedge^{q-1}M$, then taking differences
on intersections. Every class mapping to $H^q(\wedge^q E)$ can first
be matched there by lifted products, leaving an element in the
image of this connecting map. Induction proves the assertion.
\end{proof}

\begin{theorem}\label{gen}
Write $\mathbb V$ for the character variation of degree $n$ on $B$.
For each $a\in B$ the $q$-fold Higgs maps on the top line are
surjective:
\[
 \operatorname{Sym}^q T_{B,a}\otimes F^n\mathbb V_a
 \longrightarrow \Gr_F^{n-q}\mathbb V_a,\qquad 0\le q\le n .
\]
For $d\ge3$ the kernel at $q=1$ is exactly the infinitesimal rescalings,
after trivializing the line by $\omega$.
\end{theorem}
\begin{proof}
The normal sequence with toric boundary fixed is
\[
 0\to M\to T_X(-\log\partial X)=\OO_X^n
 \longrightarrow \bigoplus_{i,j}\OO_{D_{ij}}(D_{ij})\to0 .
\]
It is exact by simple normal crossings. Each component has trivial
normal bundle and is connected by Lemma~\ref{small}. Moving the
$a_{ij}$ thus gives all global sections of the right side. The
connecting homomorphism is onto $H^1(M)$ since $H^1(\OO_X)=0$,
and its kernel consists of infinitesimal torus translations.

We check the identification with the Higgs maps. For a tangent vector
to the base lift the motion locally on $X$ by vector fields preserving
the relative branch components and the toric boundary. Such lifts
exist by relative normal crossings. Their differences are the
\v Cech representative of the connecting class above, up to the common
choice of sign. These lifts have unique locally regular lifts to the
finite cover. In a local coordinate $w^b=x$ a derivation $v$ tangent
to $x=0$ acts by $v(w)=w\,v(x)/(bx)$, with the same formula applied
independently at crossings. The differences upstairs therefore give
the ordinary Kodaira--Spencer class of the smooth projective family.
The infinitesimal period map acts by cup and contraction with this
class \cite{Gri}. Contraction commutes with the character identification
\eqref{eig} since $\dd x/x=b\,\dd w/w$. The $q$-fold map on the
top line is consequently the product of the $q$ connecting classes,
followed by the map of Lemma~\ref{sur} and contraction with $\omega$.
It is symmetric since the signs in cup and wedge cancel. The preceding
two lemmas prove surjectivity.

For $d\ge3$ the coefficient of $t^{d-2}$ in \eqref{mainP} is
$d-1+2+\sum_i(r_i-2)=m-d+1$. This gives equality after quotienting
out by the $d-1$ torus directions. For $d=2$ the corresponding
dimension is $m-3$. All three projective directions annihilate the
period map, since motion by projectivities on the line gives locally
isomorphic branched covers with their characters. The marked points
are distinct, so these directions span the full kernel.
\end{proof}

\section{Monodromy and the scalar period}
We finish the proofs of Theorems~\ref{main} and~\ref{hig}.
Filter the de Rham bundle of $\mathbb V$ by the Hodge filtration.
The images of derivatives of order $q$ of $\omega$ in the quotient
of degree $n-q$ are its iterated Higgs images by Griffiths transversality.
By lifting successively from the quotients in Theorem~\ref{gen},
derivatives of orders at most $n$ span every fibre. In particular the
top line generates the flat bundle.

Here is the irreducibility argument. The full smooth projective
cohomology is semisimple as a complex local system and its flat
endomorphisms form a Hodge substructure of the endomorphisms of
a fibre, with constant Hodge decomposition on the base, by the
fixed part and semisimplicity theorems of Deligne
\cite[(4.2.6), (4.2.8)(i)]{Del}.
The same decomposition by types holds for the corner cut out by
the projector to $\chi$, since this is a flat endomorphism of type
$(0,0)$. One can apply the rational statement to the full family
and take complex eigenspaces afterwards. A flat endomorphism of
$\mathbb V$ of type $(b,-b)$ with $b>0$ kills the top line and
therefore all its derivatives. A negative type also vanishes by
taking the adjoint under a flat polarizing Hermitian form. Indeed
one can use an invariant polarization on the full cohomology by
averaging over $G$, and its associated flat Hermitian form pairs
each Hodge summand nondegenerately with itself and orthogonally to
the others. The adjoint has the opposite type. Finally an endomorphism
of type $(0,0)$ acts on the top line by a scalar, locally constant
because it lies in the finite spectrum of a flat map. Subtracting
this scalar kills the line. The flat endomorphism algebra is thus
$\CC$ and semisimplicity implies irreducibility.
This argument works on any connected finite \'etale cover of $B$.
The tangent spaces are unchanged and the pulled-back family remains
smooth projective over a smooth algebraic base. By Riemann existence
this gives irreducibility on every finite-index subgroup of the
fundamental group.

\paragraph{Passage to a scalar function.}
The integration torus in \eqref{form} lifts in the convergence region
to a closed cycle on $\widetilde X$ by the chosen branches. Projecting
its functional to $\mathbb V^\vee$ gives a nonzero vector since
$f$ tends to one as the coefficients tend to zero. Its continuation
orbit spans the whole dual by irreducibility. Pairing flat functionals
with $\omega$ gives an injective map to scalar germs, since a zero
germ annihilates all derivatives. This proves the asserted continuation
rank. In algebraic de Rham cohomology, $\omega$ and its derivatives
are rational sections on $B$. Any rational linear relation among
the corresponding derivatives of the scalar germ continues against
the full orbit of the functional and hence holds for the sections.
One may remove the polar locus of the coefficients, since removing
a divisor from a smooth complex base induces a surjection on fundamental
groups. The dimension of the span of the scalar derivatives over
$\CC(a)$ is therefore exactly $\rk \mathbb V$, as claimed.

\section{Integral row sums and cyclotomic translates}\label{broadsec}

We now allow the weights in Theorem~\ref{broad}. All the $a_{ij}$
still vary independently subject to \eqref{good}. The torus
integral \eqref{form} is unchanged. In projective coordinates the
volume form and inverse powers of linear forms acquire the extra
monomial $\prod_i X_i^{s_i-1}$. In Proposition~\ref{gkz} the variable
Euler parameters become $-s_i$, with the same normalized volume.

\begin{proposition}\label{hp2}
The Hodge polynomial is \eqref{broadP}. The top dimension and
the relation to the inverse character are
\[
 h^{n,0}_\chi=\prod_i s_i-\prod_i(s_i-1),\qquad
 \bfP_{\mathbf r-\mathbf s}(t)=t^n\bfP_{\mathbf s}(1/t).
\]
The form \eqref{form} is a nonzero holomorphic top form in this character.
\end{proposition}
\begin{proof}
The meromorphic generator $\prod_i y_i^{-1}$ now has order $s_i$
at the infinity of the $i$th projective line. There is still no
inertia at infinity, so Proposition~\ref{clean} and
Corollary~\ref{middle} hold unchanged. The local calculation in
\eqref{eig} gives
\[
 \mathcal E_{\mathbf s}=\OO_X\left(-\sum_i(r_i-s_i)H_i\right),
 \qquad K_X(D)\otimes\mathcal E_{\mathbf s}
           =\OO_X\left(\sum_i(s_i-1)H_i\right).
\]
The form is regular at a branch since $b-a\ge1$ in the local
root calculation. At each toric divisor where $z_i$ is infinite
its order after multiplying by the log volume is $s_i-1\ge0$.
It is nonzero on a dense open set.

In Theorem~\ref{hp} the factor for row $i$ becomes
\[
 e^{-(r_i-s_i)H_i}\left(\frac{1+y}{1+ye^{-H_i}}\right)^{r_i}
 =1+\frac{s_i y-r_i+s_i}{1+y}H_i .
\]
Thus in \eqref{rr} the term $t+r_i-1$ becomes $r_i-s_i+s_i t$.
Subtracting $1+t$ and expanding over the proper subsets proves
\eqref{broadP}. Since $B_b(t)$ is monic of degree $b-1$, the
coefficient of $t^n$ is $\sum_{J\subsetneq[d]}\prod_{i\in J}(s_i-1)$,
giving the first identity. Reversing the linear factors and using
the symmetry of $B_b(t)$ gives the second, in agreement with complex
conjugation on the cover.
\end{proof}

\begin{lemma}\label{scalar}
If the character for the given integral row sums is irreducible,
the scalar continuation and differential ranks of \eqref{f} both
equal $\bfP_{\mathbf s}(1)$.
\end{lemma}
\begin{proof}
As in Theorem~\ref{main}, the period tends to one, hence the torus
functional is nonzero and its orbit spans the dual. The kernel of
the map from flat functionals to scalar germs obtained by evaluating
on \eqref{form} is monodromy invariant. Indeed the form is a
single-valued algebraic section on the family and a zero germ
continues to zero. The kernel is proper and hence zero. Thus no
nonzero functional annihilates every Taylor coefficient of the
section in a local flat frame. These coefficients, equivalently all
covariant derivatives at the base point up to factorials, span the
fibre. A finite spanning subset has full rank over $\CC(a)$.
Continuing rational relations against the full orbit as in the
proof of Theorem~\ref{main} gives the scalar differential rank.
This argument gives no derivative order bound of $n$.
\end{proof}

\begin{proposition}\label{conjugates}
Start with sums one and replace the weights by
$\lambda'_{ij}=\{u\lambda_{ij}\}$, where braces mean fractional part
and the same positive integer $u$ is prime to $l=\operatorname{lcm}_i l_i$.
The new character remains irreducible on every connected finite
\'etale cover of $B$. Its scalar ranks are $\bfP(1)$.
\end{proposition}
\begin{proof}
The new sums are integral and the weights still in the open unit
interval. On the same normalized cover take
\[
 y'_i=y_i^u\prod_j(1-a_{ij}z_i)^{-\lfloor u\lambda_{ij}\rfloor}.
\]
These satisfy the new equations and generate the same field because
$\gcd(u,l_i)=1$. Uniqueness of normalization identifies the covers.
The character in the old coordinates is $\chi^u$. The full cohomology
has rational monodromy and deck actions, so the two projectors are
conjugate by $\zeta_l\mapsto\zeta_l^u$ over the cyclotomic field.
For any finite-index subgroup the dimensions of the corresponding
commutants agree. The commuting equations are linear over this
field and a finite subset suffices in finite dimension.
The first commutant has dimension one by the proof of
Theorem~\ref{main}. Semisimplicity on the corresponding finite
cover gives the assertion for the second corner. Lemma~\ref{scalar}
applies since \eqref{broadP} is independent of $\mathbf s$ at $t=1$.
\end{proof}

For three rows each equal to $(1,1,1,2)/5$, taking $u=2$ gives
three rows $(2,2,2,4)/5$ with sums two. The Hodge polynomial changes
from $19+10t+t^2$ to $7+16t+7t^2$. Both ranks are thirty. The second
top space has dimension seven. A row of four weights $1/2$, on the
other hand, has sum two under every allowable automorphism.

\section{Irreducibility by convolution on the parameter torus}\label{mc}

We work on the parameter torus modulo row scaling. This differs
from the multiplication map on individual fibres in
Corollary~\ref{middle}. We include the comparison of middle images
needed to justify successive convolutions.

For an affine map $h$ and a complex perverse sheaf $P$, put
\[
 I_h(P)=\operatorname{im}
 \big({}^pH^0 Rh_!P\longrightarrow{}^pH^0 Rh_*P\big).
\]
For composable affine maps $h,g$ one has
\begin{equation}\label{subq}
 I_{gh}(P)\ \text{is a subquotient of}\ I_g(I_h(P)).
\end{equation}
Indeed $Rh_!P$ lies in perverse degrees $\ge0$ and $Rh_*P$ in
degrees $\le0$ by affine vanishing and duality \cite{BBD}.
The same inequalities for $g$ show by truncation that degree zero
of either composite is computed by taking degree zero at both
stages. More precisely put $A=Rh_!P$, $B'=Rh_*P$. Precompose
with $Rg_!({}^pH^0 A\to A)$ and postcompose with
$Rg_*(B'\to{}^pH^0 B')$. Both maps are isomorphisms in perverse
degree zero by the bounds just given. Naturality reduces the
resulting comparison to the morphism
$ {}^pH^0 A\to A\to B'\to{}^pH^0 B'$, which factors through $I_h(P)$.
Thus in perverse degree zero the comparison for $gh$ factors as
\[
 {}^pH^0 Rg_!({}^pH^0 Rh_!P)
 \longrightarrow{}^pH^0 Rg_! I_h(P)
 \longrightarrow{}^pH^0 Rg_* I_h(P)
 \longrightarrow{}^pH^0 Rg_*({}^pH^0 Rh_*P).
\]
This proves \eqref{subq}. Exterior product with a fixed perverse
sheaf preserves this argument by exactness and the product formula.

\begin{lemma}\label{mcstep}
Let $Q$ be an algebraic torus, $\nu:\CC^*\hookrightarrow Q$ a
primitive cocharacter, and $P$ a simple perverse sheaf on $Q$.
Let $K$ on $\CC^*$ be the shifted clean extension of a rank-one
Kummer system in $1-u$ with nontrivial monodromy about $u=1$.
For $h(q,u)=q\nu(u)$ the object $I_h(P\boxtimes K)$ is simple or zero.
\end{lemma}
\begin{proof}
Split $Q=Q_0\times\CC^*$ with $\nu$ the last coordinate. Write
$s$ for that coordinate, $z=su$ for the output and $t=z-s$.
The Kummer factor in $1-u=-t/s$ is the external product of the
Kummer factor in $t$ and the inverse factor in $s$, up to a constant
line, with the perverse shift on the $t$ factor. Twist $P$ by
the inverse system in $s$ and take its intermediate extension $M$
across $s=0$ to $Q_0\times\mathbb A^1_s$. It is simple.
Let $N$ be the clean perverse Kummer extension in $t$ on $\mathbb A^1$.
Over $z\ne0$ the original map factors as the open inclusion
$s\ne0$ followed by addition $z=s+t$ over $Q_0$.
This open inclusion is affine. Its middle image is the restriction
of $M\boxtimes N$ to $z\ne0$, by the characterization of intermediate
extension and the exterior product formula. The condition $u\ne0$
is automatic here. By \eqref{subq} and open base change it suffices
to prove simplicity or vanishing for the middle additive convolution
on the full affine line over $Q_0$. Restriction of a simple perverse
sheaf to a Zariski open is simple or zero.

We verify the relative version of the Fourier argument of
\cite[\S1.2, (1.2.1)--(1.2.2)]{DS}. Use algebraic regular
holonomic left $D$-modules for the inputs and the direct images
by Riemann--Hilbert \cite{HTT}. Intermediate Fourier transforms
are taken in the holonomic category. Denote by $\mathcal F$ the
Fourier transform in the line variable alone, sending
$\partial_s$ to $\xi$ and $s$ to $-\partial_\xi$. It is an exact
equivalence by the Weyl algebra isomorphism acting identically on
the operators of the affine torus $Q_0$. Holonomicity is preserved,
for example by the exponential kernel description and stability
under holonomic direct image.

The transform of the star direct image for addition is
\[
 \mathcal F M\ \mathop{\otimes}^{\mathbf L}_{\CC[\xi]}\ \mathcal F N .
\]
Indeed in coordinates $(s,z=s+t)$ the relative de Rham differential
for addition is $\partial_s-\partial_t$ in the original coordinates.
After Fourier transform on both inputs it gives the two-term
resolution imposing equality of the Fourier variables, with cokernel
in degree zero. The output $-\partial_\xi$ corresponds to
multiplication by $s+t$ and the $Q_0$ operators are unchanged.
For the shriek image take the holonomic dual of the formula for
the dual inputs, with simultaneous reflection of Fourier coordinates.
This follows by transposition of the Weyl generators since Fourier
transform interchanges with duality up to $\xi\mapsto-\xi$, leaving
the other generators unchanged.

A Kummer module of nonintegral exponent $\alpha$ transforms to one
of exponent $-1-\alpha$ by the Euler operator. This is a free
rank-one connection on $\xi\ne0$ extended by localization, flat
over $\CC[\xi]$. The same holds for its dual. Both transformed
images are therefore modules in degree zero. Write $j$ for the open
where $\xi\ne0$. The transformed star image is $j_+$ of the
restriction of $\mathcal F M$ twisted by the transformed Kummer
connection. The transformed shriek image is the dual extension
$j_!$ of the same twist by the duality formula. The restriction
is simple or zero by localization of a simple module, and twisting
preserves simplicity. Any map from this $j_!$ to this $j_+$ has
zero or simple image. Indeed adjunction identifies it with a map
of the restrictions, either zero or an isomorphism. In the latter
case the image is the intermediate extension. This applies to
the transformed comparison map. Invert Fourier transform and
apply \eqref{subq} to conclude.
\end{proof}

\begin{theorem}\label{mct}
For the integral sums of Theorem~\ref{broad}, the character local
system on $B$ is irreducible.
\end{theorem}
\begin{proof}
Write $A=(\CC^*)^m$ with coordinates $u_{ij}$. Embed $T$ by
repeating $z_i$ in the $r_i$ slots of its row. Put $Q=A/T$ with
quotient $h:A\to Q$. Each coordinate cocharacter projects to
a primitive cocharacter of $Q$. Indeed $u_{ij}/u_{ik}$, $k\ne j$,
is trivial on $T$ and pairs to one with that cocharacter. The map
$h$ multiplies these $m$ cocharacters.

On $A$ take the exterior product $P$ of the clean Kummer extensions
in $1-u_{ij}$ shifted by one in each factor, with the monodromies
of the character system $L$. Then $I_h(P)$ is simple or zero.
Start with the skyscraper at the identity of $Q$ and multiply in
the coordinates successively. At each step use \eqref{subq} for
the preceding multiplication times the identity on the new factor,
followed by multiplication by the new cocharacter. All maps are
affine, so induction follows from Lemma~\ref{mcstep}.

The open $B$ is saturated for $T$. On a fibre above the class of
$a\in B$, write $u_{ij}=a_{ij}z_i$. The complement of the branch
divisors in this fibre identifies with $W$ of Corollary~\ref{middle}.
The restricted complex is extension by zero of $L[m]$ from $W$.
These identifications compute both direct images locally on $B/T$.
Indeed the quotient of tori splits and over a section the family
is the complement of a relative normal crossing divisor in the
smooth proper compact model. The normalized cover gives the same
local triviality with coefficients by taking the character.
Ordinary and compactly supported cohomology thus commute with
base change here. Since $\dim Q=m-n$, the perverse degree-zero map
restricts to $H_c^n(W,L)\to H^n(W,L)$ shifted by $\dim Q$. Its
image is nonzero by Proposition~\ref{hp2} and Corollary~\ref{middle}.
The simple image on $Q$ therefore restricts to an irreducible local
system, up to shift, on $B/T$. Its pullback to $B$ gives the desired
character by the fibre identification above. It remains irreducible
since the split quotient induces a surjection of fundamental groups.
\end{proof}

Combining this with Proposition~\ref{hp2}, Lemma~\ref{scalar} and
Proposition~\ref{conjugates} proves Theorem~\ref{broad}. The stronger
finite-index conclusion is proved here for cyclotomic translates
of sums one.

\section{A smooth Calabi--Yau model for pairs}\label{resolution}
Suppose $r_i=2$ and $\lambda_{ij}=1/2$ throughout.
Over $X$ take the double cover $Y$ with branch divisor $D$,
using $\OO_X(-K_X)$ as its square-root bundle. It is the quotient of
$\widetilde X$ by $\ker\chi$ and is birational to the double cover
of $\PP^{d-1}$ branched along the $2d$ cyclic hyperplanes. Indeed on the
torus the product of the $y_i$ gives its square-root coordinate and
the projective denominators multiply to a square. Our resolution
is over the toric model.

\begin{theorem}\label{cy}
There is a smooth projective crepant resolution $\widehat Y\to Y$.
It has trivial canonical bundle and $h^{p,0}=0$ for $0<p<n$.
The deck involution lifts. Its anti-invariant cohomology is the
character variation of Theorem~\ref{main} with Hodge polynomial
$B_d(t)$, and its invariant cohomology is diagonal with
\[
 \sum_j h^{j,j}_+ t^j =
 \sum_{2k<d}\binom d{2k}4^k t^k A_{d-2k}(t).
\]
\end{theorem}
\begin{proof}
Use the normal crossing case of the double-cover procedure of
\cite{IL}. Blow up the intersection of any two remaining intersecting
branch components in the base, replacing the branch by its strict
transform. Locally these are two coordinate functions. The new branch
components are disjoint over the centre for this pair, and the branch
remains simple normal crossing. Its class changes by subtracting
twice the exceptional divisor from the pullback. The canonical class
of the base changes by adding that divisor to the pullback, so the
log canonical divisor with coefficient $1/2$ pulls back. Locally
the new square root is the old one divided by an exceptional equation,
giving a morphism to the previous cover. It is crepant by the double
cover formula. In finitely many steps the branch becomes disjoint
and the resulting cover is smooth.

Above a centre point outside the other branch components the reduced
fibre is the connected double cover of the exceptional $\PP^1$ branched
at two distinct points, hence a projective line. Over a centre point
also on another branch component the exceptional line lies in that
remaining branch and the reduced fibre is a projective line fixed
pointwise. In a chart $x_2=u x_1$ the normalized equation is
$w^2=u x_3\cdots x_k$ up to a unit. If $x_3=0$ at the centre point,
the entire exceptional fibre has $w=0$ after reduction. Thus the fibre cohomology has trivial deck action.
The cone of the pullback of constant sheaves to the derived direct
image is supported on the centre, where the original deck involution
acts trivially and the stalks have trivial action by proper base change.
The negative summand therefore survives unchanged. This respects
Hodge structures by functoriality. Initially the negative summand is
$H^*(\widetilde X)_\chi$ by rational cohomology of a finite quotient.

The invariant part is the cohomology of the final blown-up base.
For a subset $S$ of the original branch labels let $D_S$ denote
the intersection of their current strict transforms, with empty
index denoting the whole current base. When a pair $P$ is blown up,
intersections containing both labels disappear. Those containing
exactly one are unchanged up to isomorphism, since the induced centre
is Cartier or empty. For $S$ disjoint from $P$, $D_S$ is blown up along
$D_{S\cup P}$, either empty or of codimension two. These statements
follow in coordinate charts. Initially each nonempty intersection is
$X_{d-|S|}$, giving diagonal Hodge types. These persist by the blowup
formula. On the corresponding diagonal polynomials $b(S)$ the last
operation is
\[
 b(S)\longleftarrow b(S)+t b(S\cup P).
\]
An empty intersection contributes zero. Consider the sum of
$t^{|S|/2} b(S)$ over even $S$. Each term lost from a set containing
$P$ is transferred to $S\setminus P$ with exactly the same weight.
Thus that sum is invariant. At the end only the empty set contributes.
Initially one may choose $2k<d$ distinct pencils and one of two labels
in each, giving the formula. The canonical bundle and Hodge vanishings
now follow.
\end{proof}

For $d=3$ the resolved double plane has a sixteen-dimensional invariant
part in bidegree $(1,1)$. Its additional four dimensions in that bidegree
are in the moving character. For $d=4$ the formula gives
$h^{1,1}=9+24=33$, $h^{2,1}=5$ and Euler number $56$ for the smooth
threefold. There are $\binom83-4\binom43=40$ ordinary triple
points in addition to the four ordinary quadruple points. These
incidence counts, Hodge numbers and Euler number already occur in
Cynk and Meyer \cite[Table~1, p.~187, row~77]{CM}. Agreement of the
numerical data alone does not identify moduli components.
Theorem~\ref{hig} gives an infinitesimally complete
five-parameter deformation of this threefold. Indeed the blowups are
relative over $B$, the entire third cohomology is anti-invariant, and
contraction with the volume form identifies the tangent cohomology
with $H^{2,1}$. For $d=5$ one finds $h^{1,1}=56$, $h^{3,1}=6$ and
$h^{2,2}=292$, including the anti-invariant contribution $16$.

\section{How much information each derivative supplies}

A rank by itself does not say how many derivatives must be kept,
or what is lost on passing to a subfamily. For the sums-one
situation we can read the answer for the full space from the
same Hodge polynomial. This also explains why the transverse
calculation of \cite{Rec,Tree} is needed.

\begin{corollary}\label{orders}
At every admissible point let $J_k$ be the span of the values
of all flat derivatives of $\omega$ of orders at most $k$ in
the full parameter space. For $0\le k\le n$ one has
\[
 J_k=F^{n-k}\mathbb V,\qquad
 \dim J_k=\sum_{j=0}^k[t^{n-j}]\bfP(t).
\]
The scalar derivatives of \eqref{f} up to the same order have
this rank over $\CC(a)$. In particular order $n$ is necessary
and sufficient to attain the full rank.
\end{corollary}
\begin{proof}
Transversality puts $J_k$ in the indicated filtration. At order
zero the form spans $F^n$. At step $k$ the image in the quotient
by $F^{n-k+1}$ is precisely the iterated Higgs image, independent
of lower derivatives introduced by changing coordinates.
Theorem~\ref{gen} makes this image surjective. Subtracting an
appropriate derivative combination reduces any element of the
filtration to the preceding step. The scalar relation argument
above works with this finite list of sections, since the orbit
of the integration functional is still the full dual. Finally
$[t^0]\bfP(t)>0$ by \eqref{mainP}, so $J_{n-1}$ is proper.
\end{proof}

For four quadratic pairs the ranks in orders zero through three
are $1,6,11,12$. On imposing $\prod_i a_{i1}a_{i2}=1$, one
direction becomes transverse. To see the distinction locally put
$a_{i1}=\gamma_i h_i$, $a_{i2}=\gamma_i/h_i$,
$u_i=(h_i+h_i^{-1})/2$ and $v=\prod_i\gamma_i$, with $v=1$
on the chosen sheet. After removing row rescalings the variables
$u_i,v$ are local coordinates, since $h_i^2\ne1$.
The gauged scalar section on a convergence region is
\[
             v^{1/2}\sum_{k\ge0}v^k\prod_i P_k(u_i).
\]
The operator $v\partial_v$ inserts $k+1/2$. This calculation
is made before restriction, with continuation to the reciprocal
divisor. It explains the weight $2k+1$ in the later Legendre
sums. A series on a boundary of convergence need not be
termwise differentiable there.

More precisely \cite{Rec} proves that the tangential and first
normal generators on the reciprocal locus have ranks
$(B_d(1)+2^{d-1})/2$ and $(B_d(1)-2^{d-1})/2$ for $d\ge3$.
For $d=4$ the full twelve are thus accounted for by ten and two.
The algebraic correspondence of \cite{Tree} uses the second
generator, not the whole twelve-dimensional space. On the
arithmetic side the finite count of \cite{Count} computes the
whole character by extension-field traces, and the involution
is needed to isolate the smaller factor. None of these later
comparisons enters the proof of Corollary~\ref{orders}.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/VIII/}. The principal entry points are \path{Code/VIII/check.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

On a subfamily additional endomorphisms and algebraic cycles can
reduce the rank. The full family theorem gives no uniform order
assertion for a single ordinary differential equation on a chosen line.
Branch values at zero or infinity can alter the boundary extension.
For instance $a_{ij}=0$ violates the nonzero condition. A further
problem is to determine which one-dimensional subfamilies have
arithmetic uniformization or admit explicit CM evaluations.
The present calculation by itself implies no universal formula
for a power of $1/\pi$.

The script \texttt{check.py} compares the Hodge formula with independent
Euler counts by strata, checks the polynomial identities and inverse
character symmetry for integral sums and compares
different orders of resolving the branch. It uses exact integer
arithmetic and the Python standard library. Run it with assertions
enabled. These checks concern the combinatorics.

\section*{Preparation and review}
This working draft was developed with AI assistance for the arguments,
computations and exposition. Independent author review and a further
priority check are pending. The statements are intended for mathematical
verification before circulation.

\end{document}